\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{xcolor,url}
\definecolor{adblue}{rgb}{0,0,0.7}
\definecolor{adpurple}{rgb}{0.36,0,0.36}
\usepackage[colorlinks=true,linkcolor=adblue,citecolor=adblue,
 urlcolor=adpurple]{hyperref}
\hypersetup{pdftitle={Counting subgroups and conjugacy classes of permutation groups},
 pdfauthor={Igor Pak}}

\makeatletter
\def\th@plain{\thm@notefont{}\itshape}
\def\th@definition{\thm@notefont{}\normalfont}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\def\ff{\mathbb F}
\def\zz{\mathbb Z}

\def\Ga{\Gamma}
\def\la{\lambda}
\def\si{\sigma}
\def\be{\beta}
\def\<{\langle}
\def\>{\rangle}

\newcommand{\textsu}[1]{\textup{\textsf{#1}}}
\newcommand{\ComCla}[1]{\textup{\textsu{#1}}}
\newcommand{\sharpP}{\ComCla{\#P}}
\def\SP{\sharpP}
\newcommand{\NP}{\ComCla{NP}}

\allowdisplaybreaks[2]

\title[Counting subgroups and conjugacy classes]
{Counting subgroups and conjugacy classes\\
of permutation groups}
\author{Igor Pak}
\date{November 29, 2026}

\begin{document}
\begin{abstract}
We prove that counting subgroups of a permutation group given by
generators is $\SP$-complete, and that counting its conjugacy classes
is $\SP$-hard.  The subgroup result also holds for abelian, nilpotent
and solvable subgroups.  The conjugacy-class problem is $\SP$-complete
for groups of nilpotency class at most two, with hardness already
for groups of exponent three.  Both proofs use groups associated
with graphs.  We also relate the counts to graph independence
polynomials, class-counting polynomials and the Tutte polynomial.
All hardness results are under polynomial-time Turing reductions.
\end{abstract}
\maketitle
\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{Foreword}
A short list of permutations can generate a group of exponential
order, yet its order can be computed and membership can be tested
in polynomial time~\cite{FHL80,Ser03}.  We study two basic counting
problems in this setting: the numbers of subgroups and conjugacy
classes.  The complexity of the latter problem was asked
in~\cite[$\S$13.5(5)]{Pak24}.  Both hardness proofs use the same
family of groups associated with graphs.

\subsection{Counting problems and conventions}\label{ss:conventions}
Let $S_d$ be the group of permutations of $\{1,\ldots,d\}$, where
$d\ge1$.  A permutation group $G=\<s_1,\ldots,s_t\>\le S_d$ is
given by the image lists $s_i(1),\ldots,s_i(d)$ of its generators.
The generators may be redundant.  We assume $t\ge1$; the trivial
group can be given by an identity generator.  An empty list used
inside an algorithm generates the trivial subgroup.

We count subgroups as distinct subsets of~$G$, including the trivial
subgroup and~$G$ itself.  In particular, conjugate subgroups are
counted separately.  Two elements $g,h\in G$ are \emph{conjugate}
if $h=x^{-1}gx$ for some $x\in G$; their equivalence classes are the
\emph{conjugacy classes}.  Recall that a group is abelian if all
its elements commute.  Write
\[
 s(G)=\#\{H:H\le G\},\qquad
 a(G)=\#\{H:H\le G,\ H\text{ is abelian}\},
\]
and let $k(G)$ be the number of conjugacy classes of~$G$.

A function $f$ belongs to~$\SP$ if there are a polynomial~$b$ and
a polynomial-time predicate~$R$ such that
\[
 f(x)=\#\{y\in\{0,1\}^{b(|x|)}:R(x,y)\}.
\]
The class~$\NP$ consists of the decision problems asking whether
such a witness exists.  Following Valiant~\cite[$\S$2]{Val79a},
the class~$\#\NP$ consists of functions counting the accepting
computations of a polynomial-time nondeterministic Turing machine
with an oracle for a fixed language in~$\NP$.  The oracle answers
membership queries in one step; only the nondeterministic choices
of the machine contribute to the count.  In particular,
$\SP\subseteq\#\NP$.

A \emph{polynomial-time Turing reduction} computes one function
in polynomial time using exact values of another function on
inputs of its choice.  For either of the classes $\SP$ and
$\#\NP$, a function is \emph{hard} for the class if every function
in the class has such a reduction to it, and \emph{complete} if,
in addition, it belongs to the class.
All counting outputs are in binary, and all hardness results below
use this reduction convention.

For group elements, put $[x,y]=x^{-1}y^{-1}xy$.
For subgroups $A,B$, let $[A,B]$ be the subgroup generated by the
commutators $[a,b]$, with $a\in A$ and $b\in B$.  In particular,
$[G,G]$ is the \emph{commutator subgroup} of~$G$.
The \emph{center} $Z(G)$ consists of the elements commuting with
every element of~$G$.  A group has \emph{nilpotency class at most two}
if $[G,G]\le Z(G)$.
For a prime~$p$, a finite \emph{$p$-group} has order a power of~$p$.
The \emph{exponent} of a finite group is the least positive
integer~$r$ such that $g^r=1$ for every element~$g$.  We write $\ff_q$ for the field with $q$
elements when~$q$ is a prime power.

\subsection{Main results}\label{ss:main-results}

Our first result concerns all subgroups and abelian subgroups.
Both counts remain hard under strong restrictions on the input group.

\begin{thm}\label{t:subgroups}
For permutation groups given by generators, the functions $s(G)$
and $a(G)$ are $\SP$-complete.  Hardness holds for $p$-groups of
nilpotency class at most two and exponent~$p$, with the odd prime~$p$
allowed to vary.
\end{thm}

The proof is given in~$\S$\ref{s:subgroups}.  For membership in~$\SP$,
we choose one efficiently recognizable generating sequence for each
subgroup.  The hardness reduction uses groups associated with graphs
and allows the prime to vary.

For conjugacy classes, we obtain completeness for~$\#\NP$.
For groups of class at most two, the count belongs to~$\SP$,
and hardness holds at a fixed prime.

\begin{thm}\label{t:conjugacy}
For permutation groups given by generators, the function $k(G)$ is
$\#\NP$-complete.  It is $\SP$-complete on groups of nilpotency
class at most two.  For every fixed odd prime~$p$,
$\#\NP$-hardness holds for
$p$-groups of nilpotency class at most two and exponent~$p$.
\end{thm}

The $\SP$ bounds are proved in~$\S$\ref{s:conjugacy}, using
commuting pairs for hardness and central commutators for membership.
The $\#\NP$-completeness proof is given separately
in~$\S$\ref{s:np-completeness}.

We also count subgroups satisfying standard group-theoretic
conditions.  A group~$H$ is \emph{nilpotent} if the series
$H_1=H$, $H_{i+1}=[H_i,H]$ reaches the trivial subgroup, and
\emph{solvable} if the series $H^{(0)}=H$,
$H^{(i+1)}=[H^{(i)},H^{(i)}]$ does so.
A \emph{$p$-subgroup} is a subgroup whose order is a power of~$p$.

\begin{cor}\label{c:other-counts}
The numbers of nilpotent and solvable subgroups of a permutation
group are $\SP$-complete.  The same holds for the number of
$p$-subgroups when the prime~$p$ is part of the input, written in
binary.  Hardness holds under the restriction in
Theorem~\ref{t:subgroups}.
\end{cor}

Every subgroup of a group used in Theorem~\ref{t:subgroups} is a
$p$-group of class at most two, and hence is nilpotent and solvable.
Thus the three counts in Corollary~\ref{c:other-counts} all equal
$s(G)$ on those inputs.  Their membership in~$\SP$ is proved together
with the subgroup theorem.

\subsection{Paper structure}\label{ss:structure}
Sections~\ref{s:canonical} and~\ref{s:graph-groups} give the common
canonical-representative lemma and the graphical-group construction.
Sections~\ref{s:subgroups} and~\ref{s:conjugacy} prove the $\SP$
bounds, and $\S$\ref{s:np-completeness} proves $\#\NP$-completeness.
Section~\ref{s:polynomials} relates the counts to graph independence
polynomials, class-counting polynomials and the Tutte polynomial.
We discuss these connections and the prior work in~$\S$\ref{s:final}.

{\color{blue}
\subsection*{AI disclaimer}
Except for mild editing by the author,
this paper is fully written by ChatGPT-6 Pro in response to
two separate prompts.  The author made no mathematical contribution
to the paper, made no effort to check the validity of the results,
and takes no credit for obtaining them.
}
\smallskip

\section{Canonical representatives}\label{s:canonical}

We use composition $(ab)(i)=a(b(i))$ and order permutations
lexicographically by their image lists.  For $H\le S_d$ and
$g\in S_d$, its coset is $gH=\{gh:h\in H\}$.
Define a \emph{canonical generating sequence} $C(H)$ as follows.
Start with the empty sequence, which generates~$\{1\}$, and
repeatedly append the least element of~$H$ outside the subgroup
generated so far.  Stop when the sequence generates~$H$.
This is the sequence of Hulpke--Linton~\cite[Alg.~10]{HL03};
in particular, $C(\{1\})$ is empty.

\begin{lemma}\label{l:canonical}
Given generators of $H\le S_d$ and a permutation $g\in S_d$,
the least element of~$gH$ and the sequence~$C(H)$ can be computed
in polynomial time.  Moreover,
\[
 |C(H)|\le\lfloor\log_2|H|\rfloor\le\lfloor\log_2(d!)\rfloor.
\]
\end{lemma}

\begin{proof}
The first assertion is due to Arvind--Kurur: the lexicographically
least element of a right coset is computable in polynomial time by
\cite[Thm.~10]{AK06}, and their \cite[Cor.~12]{AK06} gives the same
conclusion for left cosets.  We prove only the additional assertion
about the sequence~$C(H)$.

The standard permutation-group algorithms compute orders,
membership, point stabilizers and point orbits in polynomial
time~\cite{FHL80,Ser03}.  They also find an element carrying one
point to another in the same orbit.  Use these algorithms to
compute the point-stabilizer chain
\[
 H=H_0\ge H_1\ge\cdots\ge H_d=\{1\},\qquad
 H_i=\{h\in H:h(1)=1,\ldots,h(i)=i\}.
\]
The same stabilizer-chain search finds the least element of
$H\setminus K$ for any proper subgroup $K<H$ given by generators:
at each level discard a candidate coset~$qH_i$ when
\[
 qH_i\subseteq K
 \quad\Longleftrightarrow\quad q\in K\ \text{ and }\ H_i\le K.
\]
Both conditions are checked by membership tests on~$q$ and the
generators of~$H_i$.  Some candidate survives at every level,
and the final singleton is the least element outside~$K$.

To compute~$C(H)$, start with $K=\{1\}$ and test whether every
input generator of~$H$ belongs to~$K$.  If not, append the least
element of $H\setminus K$ and enlarge~$K$.  Repeat until $K=H$.
Each appended element at least doubles the generated subgroup,
so there are at most $\lfloor\log_2|H|\rfloor$ additions.
Since $|H|\le d!$, the number of searches and the lengths of all
generating lists are polynomially bounded.
\end{proof}

\section{Groups associated with graphs}\label{s:graph-groups}

A graph is \emph{simple} if its edges are unordered pairs of distinct
vertices, with no repeated edges.  Let $\Ga=(V,E)$ be a finite simple
graph with $V=\{1,\ldots,n\}$, $n\ge1$, and $m=|E|$.
Fix an odd prime~$p$, and write $\ff_p$ for the field with $p$ elements.
The spaces $\ff_p^V$ and $\ff_p^E$ have coordinates indexed by vertices
and edges, respectively.  Define the alternating bilinear map
\[
 \be:\ff_p^V\times\ff_p^V\longrightarrow\ff_p^E,
 \qquad
 \be(v,v')_{\{i,j\}}=v_i v'_j-v_j v'_i\quad(i<j).
\]
Here \emph{bilinear} means linear in each argument, and
\emph{alternating} means $\be(v,v)=0$ for every~$v$.
On the set $P_{\Ga,p}=\ff_p^V\oplus\ff_p^E$, define
\begin{equation}\label{eq:group-law}
 (v,w)(v',w')=
 \bigl(v+v',\ w+w'+\tfrac12\be(v,v')\bigr),
\end{equation}
where $1/2$ is the inverse of~$2$ in~$\ff_p$.
These are the \emph{graphical groups} studied
in~\cite{BCGQS21,Ros22}.

A permutation action is \emph{faithful} if only the identity acts
trivially.  Its \emph{degree} is the number of points acted on.
The \emph{regular action} of a finite group on itself is left
multiplication; it is faithful and has degree equal to the group order.

\begin{lemma}\label{l:graph-group}
The operation~\eqref{eq:group-law} makes~$P_{\Ga,p}$ a group of order
$p^{n+m}$, nilpotency class at most two and exponent~$p$.
A faithful permutation representation of degree $np+mp^3$,
given by $n+m$ generators, can be constructed in time polynomial
in~$n,m,p$.
\end{lemma}

\begin{proof}
For three first coordinates $v,v',v''$, associativity reduces to
\[
 \be(v,v')+\be(v+v',v'')
 =\be(v',v'')+\be(v,v'+v''),
\]
which follows from bilinearity.  The identity is $(0,0)$, the inverse
of $(v,w)$ is $(-v,-w)$, and direct computation gives, for every integer~$r$,
\begin{equation}\label{eq:powers-commutators}
 (v,w)^r=(rv,rw),\qquad
 [(v,w),(v',w')]=(0,\be(v,v')).
\end{equation}
Every commutator lies in the central subgroup
$\{0\}\oplus\ff_p^E$.  Conversely, the commutator of the vertex
vectors for the endpoints of an edge is its edge basis vector, so
\begin{equation}\label{eq:derived}
 [P_{\Ga,p},P_{\Ga,p}]=\{0\}\oplus\ff_p^E.
\end{equation}
Every nonzero vector has order~$p$.
The assertions about order, nilpotency class and exponent follow.

For each edge~$\{i,j\}$ with $i<j$, projection onto the three coordinates
\[
 (v,w)\longmapsto(v_i,v_j,w_{\{i,j\}})
\]
is a homomorphism to the group on~$\ff_p^3$ with multiplication
\[
 (a,b,c)(a',b',c')=
 (a+a',b+b',c+c'+\tfrac12(ab'-ba')).
\]
Use the regular action of this group on~$p^3$ points.
For each vertex~$i$, also use the homomorphism $(v,w)\mapsto v_i$
and the regular action of the additive group of~$\ff_p$ on~$p$ points.
The resulting action on the disjoint union of all these sets has
degree~$np+mp^3$.

If an element acts trivially, every vertex coordinate is zero and
every edge coordinate is zero.  The action is therefore faithful,
including when~$\Ga$ has isolated vertices.
The $n+m$ coordinate basis vectors generate the group: their powers
give arbitrary vertex coordinates, and the central edge basis vectors
correct the second coordinate of any such product.
Their permutations can be written down by the displayed multiplication
formulas, in time polynomial in~$n,m,p$.
\end{proof}

The degree $np+mp^3$ controls the input size in both reductions.
Thus the construction is polynomial-time when~$p$ is fixed or is
polynomially bounded in the graph size.

\begin{lemma}\label{l:linear-subgroups}
A subset of~$P_{\Ga,p}$ is a subgroup if and only if it is an
$\ff_p$-linear subspace closed under the commutator in
\eqref{eq:powers-commutators}.
\end{lemma}

\begin{proof}
Let~$H$ be a subgroup.  The power formula gives closure under scalar
multiplication.  If $x,y\in H$, then $[x,y]\in H$, and
$xy[x,y]^{-1/2}$ is the vector sum of~$x$ and~$y$.
Here $-1/2$ denotes the corresponding exponent modulo~$p$.
Thus~$H$ is a linear subspace closed under commutators.
Conversely, if a linear subspace is closed under commutators, then
\eqref{eq:group-law} gives closure under products, and negation gives
closure under inverses.
\end{proof}

The linear description also bounds the lengths of the counting outputs.
Put $N=n+m$.  Every subgroup is spanned by a tuple of $N$ vectors,
padded by zeros if necessary.  Hence
\begin{equation}\label{eq:answer-bounds}
 a(P_{\Ga,p})\le s(P_{\Ga,p})\le p^{N^2},
 \qquad k(P_{\Ga,p})\le p^N.
\end{equation}
These bounds will justify the arithmetic in the reductions.

\section{Counting subgroups}\label{s:subgroups}

We first prove membership in~$\SP$, then reduce two graph counts
to subgroup counts by diagonal automorphisms of~$P_{\Ga,p}$.

\subsection{One witness per subgroup}\label{ss:subgroup-membership}

\begin{lemma}\label{l:membership}
All the counting functions in Theorem~\ref{t:subgroups} and
Corollary~\ref{c:other-counts} belong to~$\SP$.
\end{lemma}

\begin{proof}
Guess a sequence~$T$ of at most $\lfloor\log_2(d!)\rfloor$ permutations.
Use a fixed-length encoding consisting of its length, its entries,
and prescribed zero padding, so that each sequence has exactly one
encoding.  Reject invalid encodings.  Check that every entry belongs
to~$G$, form $H=\<T\>$, and accept exactly when $T=C(H)$.
Lemma~\ref{l:canonical} makes these tests polynomial-time.  Every subgroup of~$G$ has exactly
one accepting witness, namely its canonical sequence.  This proves
$s\in\SP$.

For~$a$, also check that every pair of generators of~$H$ commutes.
For the number of $p$-subgroups, compute~$|H|$ and check whether it is
a power of~$p$.  A nonprime input~$p$ may be assigned value zero;
primality is decidable in polynomial time~\cite{AKS04}.

Nilpotence and solvability are tested using the series defined in
$\S$\ref{ss:main-results}.  All terms of these series are normal in~$H$.
For normal subgroups $A,B$ of~$H$, their commutator subgroup
is the \emph{normal closure} in~$H$ of the commutators of their
generators.  Here the normal closure is the smallest normal subgroup
of~$H$ containing those commutators.  Indeed, this closure lies in
$[A,B]$, and the images of~$A$ and~$B$ commute in the quotient by it.  It can be computed by
repeatedly adjoining conjugates under the generators of~$H$ and
their inverses until
the generated subgroup stops growing.  Membership testing detects
each enlargement, and there are at most~$\log_2|H|$ strict
enlargements.  At every stage, discard generators already in the
subgroup generated by earlier entries; this keeps the lists
polynomially bounded.  The same bound applies to strict decreases in either
series.  Stop if two consecutive terms agree; the required property
holds exactly when the final term is trivial.  All steps are
polynomial-time permutation-group computations~\cite{FHL80,Ser03}.
Adding the corresponding test to the canonical-witness predicate
proves the remaining assertions.
\end{proof}

\subsection{A graph counting problem}\label{ss:graph-count}

Let $\Ga=(V,E)$ be a finite simple graph, with $n=|V|$ and $m=|E|$.  A set $I\subseteq V$ is \emph{independent}
if no edge has both endpoints in~$I$.
Let $\iota(\Ga)$ be the number of independent sets, including the
empty set.  Counting independent sets is $\SP$-complete~\cite[Thm~1]{Val79b}.

For $I\subseteq V$, let $e_\Ga(I)$ be the number of edges with both
endpoints in~$I$, and define
\begin{equation}\label{eq:graph-count}
 F(\Ga)=\sum_{I\subseteq V}2^{m-e_\Ga(I)}.
\end{equation}
Equivalently, $F(\Ga)$ counts pairs $(I,J)$, where $I\subseteq V$,
$J\subseteq E$, and $J$ contains every edge whose endpoints both
belong to~$I$.  For fixed~$I$, precisely $e_\Ga(I)$ edges are forced
into~$J$; all other edges may be chosen freely.

\begin{lemma}\label{l:graph-hardness}
Computing~$F(\Ga)$ is $\SP$-complete.
\end{lemma}

\begin{proof}
The description by pairs $(I,J)$ gives membership in~$\SP$.
For hardness, we recover~$\iota(\Ga)$ from polynomially many values
of~$F$.  If $m=0$, then $\iota(\Ga)=2^n$ directly, so assume $m>0$.
Index the rows and columns of
\[
 B=\begin{pmatrix}2&2\\2&1\end{pmatrix}
\]
by $0,1$.  A map $\si:V\to\{0,1\}$ specifies the set
$I=\si^{-1}(1)$.  Thus
\[
 F(\Ga)=\sum_{\si:V\to\{0,1\}}
          \prod_{\{u,v\}\in E}B_{\si(u),\si(v)}.
\]
For an integer $k\ge1$, replace every edge of~$\Ga$ by $k$ paths
of length two, using a different new internal vertex for each path.
Call the resulting simple graph~$\Ga_k$.
For one such path, summing over its internal vertex replaces~$B$
by
\[
 B^2=\begin{pmatrix}8&6\\6&5\end{pmatrix}.
\]
The $k$ paths have independent internal vertices.  Hence
\begin{equation}\label{eq:graph-interpolation}
 F(\Ga_k)=
 \sum_{\substack{b,c\ge0\\b+c\le m}}
 N_{b,c}\left(8^{m-b-c}6^b5^c\right)^k,
\end{equation}
where $N_{b,c}$ counts maps~$\si$ with exactly $b$ edges having
different endpoint values and exactly $c$ edges having both values
equal to~$1$.

There are $D=(m+1)(m+2)/2$ pairs $(b,c)$ in this sum.  The corresponding
positive integers
\[
 \la_{b,c}=8^{m-b-c}6^b5^c
          =2^{3m-2b-3c}3^b5^c
\]
are pairwise distinct: their exponents of~$3$ and~$5$ determine
$b$ and~$c$.  The system~\eqref{eq:graph-interpolation}, for
$1\le k\le D$, is therefore invertible.  Its matrix is a Vandermonde
matrix with columns multiplied by the nonzero numbers~$\la_{b,c}$.
Ordering these numbers as $\la_1,\ldots,\la_D$, the determinant is
\[
 \prod_{i=1}^D\la_i
 \prod_{1\le i<j\le D}(\la_j-\la_i)\ne0.
\]

The graph~$\Ga_k$ has $n+mk$ vertices and $2mk$ edges.
The matrix entries have $O(mD)$ bits, and
$F(\Ga_k)\le2^{n+3mk}$.  Thus exact rational linear algebra solves
this polynomial-size system in polynomial time.  Finally,
\[
 \iota(\Ga)=\sum_{b=0}^{m}N_{b,0},
\]
since $c=0$ means that $\si^{-1}(1)$ is independent.
\end{proof}

\begin{rem}
The function~$F$ is the partition function of the positive matrix~$B$.
Since $\det B=-2$, its hardness is a special case of the classification
of Bulatov--Grohe~\cite{BG05}, extended to simple input graphs by
Govorov--Cai--Dyer~\cite[Thm~8 of the extended abstract]{GCD23}.
We included the direct interpolation proof for completeness.
\end{rem}

\subsection{Diagonal automorphisms}\label{ss:congruences}

Let~$\Ga$ have $n\ge1$ vertices, and use the graphical group
$P_{\Ga,p}$ from~$\S$\ref{s:graph-groups}.  Fix an odd prime~$\ell$
dividing~$p-1$.  The multiplicative group
$\ff_p^\times$ is cyclic, so
\[
 D_\ell=\{a\in\ff_p^\times:a^\ell=1\}
\]
has order~$\ell$.  Put $T=D_\ell^V$, so that $|T|=\ell^n$.
For $t=(t_i)\in T$, define
\begin{equation}\label{eq:diagonal-action}
 \tau_t(v,w)=
 \bigl((t_i v_i)_{i\in V},\
       (t_i t_jw_{\{i,j\}})_{\{i,j\}\in E}\bigr).
\end{equation}
This is a group automorphism: the edge coordinate of
$\be((t_i v_i),(t_i v'_i))$ is $t_i t_j$ times that of~$\be(v,v')$.
The maps~$\tau_t$ therefore define an action of~$T$ on the set of
subgroups of~$P_{\Ga,p}$.  A subgroup is \emph{fixed} by this action
if every~$\tau_t$ maps it to itself.

\begin{lemma}\label{l:congruences}
For the graph~$\Ga$ above and odd primes~$\ell,p$ with $\ell\mid p-1$,
\begin{equation}\label{eq:congruences}
 s(P_{\Ga,p})\equiv F(\Ga)\pmod\ell,
 \qquad
 a(P_{\Ga,p})\equiv2^m\iota(\Ga)\pmod\ell.
\end{equation}
\end{lemma}

\begin{proof}
We first determine the fixed subgroups.  A \emph{character} of~$T$
over~$\ff_p$ is a homomorphism $\chi:T\to\ff_p^\times$.
The characters by which~$T$ acts on the coordinate lines are
\[
 \chi_i(t)=t_i\quad(i\in V),\qquad
 \chi_{\{i,j\}}(t)=t_i t_j\quad(\{i,j\}\in E).
\]
They are pairwise distinct.  Indeed, their exponent vectors are the
distinct $0$--$1$ vectors of weights one and two associated with
vertices and edges, viewed modulo~$\ell$.

For each of these characters, consider the linear operator
\[
 E_\chi=\frac1{|T|}\sum_{t\in T}\chi(t)^{-1}\tau_t.
\]
The denominator is invertible in~$\ff_p$, since $p\ne\ell$.
This operator projects onto the coordinate line with character~$\chi$.
To verify this, apply it to a coordinate vector with character~$\psi$.
The resulting scalar is $|T|^{-1}\sum_t\chi(t)^{-1}\psi(t)$.
It equals~$1$ if $\psi=\chi$ and~$0$ otherwise.
For the latter assertion, if $\eta$ is a nontrivial character, choose
$t_0$ with $\eta(t_0)\ne1$.  Multiplication by~$t_0$ permutes~$T$,
so $\sum_t\eta(t)=\eta(t_0)\sum_t\eta(t)$, and the sum vanishes.

Every $T$-invariant subspace is preserved by all~$E_\chi$.
It is consequently spanned by a set of coordinate vectors.
Conversely, every coordinate subspace is $T$-invariant.
By Lemma~\ref{l:linear-subgroups}, a fixed subgroup is therefore
specified by subsets $I\subseteq V$ and $J\subseteq E$ whose
coordinate span is closed under commutators.
For $i<j$, the commutator of the vertex vectors for~$i,j$ is the edge vector
for~$\{i,j\}$ when that edge is present, and is zero otherwise.
Thus closure holds exactly when~$J$ contains every edge with both
endpoints in~$I$.  The number of fixed subgroups is~$F(\Ga)$.

Such a subgroup is abelian exactly when~$I$ is independent.  The
central edge coordinates indexed by~$J$ may then be chosen freely.
There are therefore $2^m\iota(\Ga)$ fixed abelian subgroups.

By the orbit--stabilizer formula, every orbit of the $\ell$-group~$T$
has size a power of~$\ell$.  Every orbit with more than one element
contributes zero modulo~$\ell$.  Applying this observation first to
all subgroups and then to the abelian subgroups proves
\eqref{eq:congruences}.
\end{proof}

The action of~$T$ and the sums defining~$E_\chi$ are used only to prove
the congruences.  The reduction does not enumerate~$T$ or its orbits.

\subsection{Proof of Theorem~\ref{t:subgroups}}\label{ss:subgroup-proof}

We use the effective form of Linnik's theorem: there are absolute,
effectively computable constants $C,L>0$ such that the least prime
$p\equiv a\pmod q$ is at most $Cq^L$ whenever $a,q$ are coprime
positive integers~\cite[Thm~1.1]{Xyl11}.  We also use the bound
$O(j\log(j+2))$ for the $j$th prime~\cite{RS62}.

\begin{proof}[Proof of Theorem~\ref{t:subgroups} and
Corollary~\ref{c:other-counts}]
Membership in~$\SP$ follows from Lemma~\ref{l:membership}.
For hardness, let~$\Ga$ have $n\ge1$ vertices and $m$ edges.
Both $F(\Ga)$ and $2^m\iota(\Ga)$ are at most~$2^{n+m}$.
Choose the first $n+m+1$ odd primes~$\ell$, and let~$M$ be their
product.  Then
\[
 M\ge3^{n+m+1}>2^{n+m}.
\]
Each~$\ell$ is polynomially bounded in the graph size, and these
primes can be found by trial division in polynomial time.

For each~$\ell$, search the progression $1+\ell,1+2\ell,\ldots$
until a prime~$p$ is found.  It is odd, and Linnik's theorem gives
$p\le C\ell^L$.  Thus the number of candidates and their numerical
values are polynomially bounded in the graph size.  Trial division
therefore suffices for a deterministic polynomial-time search.
Construct~$P_{\Ga,p}$ by Lemma~\ref{l:graph-group}; its degree
$np+mp^3$ is also polynomially bounded.

To recover~$F(\Ga)$, query~$s(P_{\Ga,p})$ for each chosen~$p$ and
reduce the answer modulo~$\ell$.  Lemma~\ref{l:congruences} gives
$F(\Ga)\bmod\ell$.  The Chinese remainder theorem determines a
unique integer in $\{0,\ldots,M-1\}$ with these residues.  Since
$F(\Ga)<M$, this integer is~$F(\Ga)$.  Combining this reduction
with Lemma~\ref{l:graph-hardness} proves that~$s$ is $\SP$-hard.

To recover~$\iota(\Ga)$ from~$a$, make the same queries for
$a(P_{\Ga,p})$.  The second congruence in
Lemma~\ref{l:congruences} gives the residues of
$2^m\iota(\Ga)$.  Reconstruct this integer by the same procedure
and divide by~$2^m$.  Counting independent sets is $\SP$-complete,
so~$a$ is $\SP$-hard.

All arithmetic has polynomial bit complexity.  The answer bound
\eqref{eq:answer-bounds} gives at most
$(n+m)^2\log_2p+1$ bits for each subgroup count, and~$M$ is a
product of polynomially many polynomially bounded integers.
The Chinese remainder reconstruction consequently takes
polynomial time.  A graph with no vertices is handled directly.

Every group queried is a $p$-group of class at most two and
exponent~$p$.  Its subgroups also have class at most two and
$p$-power order, and are therefore nilpotent and solvable.
Their counts in Corollary~\ref{c:other-counts} all equal~$s$ on
these inputs.  The same reduction proves their hardness, supplying
the prime~$p$ in binary when counting $p$-subgroups.
The prime~$p$ varies in all these reductions.
\end{proof}

\section{Counting conjugacy classes}\label{s:conjugacy}

We use the same graphical groups, now with a fixed odd prime~$p$.
The commutator equations give an exact graph-homomorphism count,
so this reduction requires no reconstruction from congruences.

\subsection{Commuting pairs and graph homomorphisms}\label{ss:commuting}
For a finite group~$P$ and $g\in P$, the \emph{centralizer}
$C_P(g)=\{h\in P:hg=gh\}$ consists of the elements commuting
with~$g$.  The number of ordered commuting pairs is
\begin{equation}\label{eq:commuting-pairs}
 \#\{(g,h)\in P^2:gh=hg\}
 =\sum_{g\in P}|C_P(g)|=|P|k(P).
\end{equation}
Indeed, a conjugacy class represented by~$g$ has
$|P|/|C_P(g)|$ elements, so every class contributes~$|P|$ to the sum.

Define a graph~$H_p$, with loops allowed, by
\[
 V(H_p)=\ff_p^2,\qquad
 (a,b)\sim(c,d)\quad\Longleftrightarrow\quad ad-bc=0.
\]
A \emph{graph homomorphism} is a map on vertices that sends each
edge to an edge.  Let $\operatorname{hom}(\Ga,H_p)$ be the number
of these maps from~$\Ga$ to~$H_p$.

\begin{lemma}\label{l:class-identity}
For a finite simple graph~$\Ga$ with $n\ge1$ vertices and $m$ edges,
and an odd prime~$p$,
\begin{equation}\label{eq:class-identity}
 k(P_{\Ga,p})=p^{m-n}\operatorname{hom}(\Ga,H_p).
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:powers-commutators}, the elements $(v,w)$ and
$(v',w')$ commute if and only if
\[
 v_i v'_j-v_j v'_i=0\qquad\text{for every }\{i,j\}\in E.
\]
These are precisely the conditions that
$i\longmapsto(v_i,v'_i)$ be a homomorphism to~$H_p$.
The two edge coordinates $w,w'\in\ff_p^E$ are unrestricted,
giving $p^{2m}$ choices.  By~\eqref{eq:commuting-pairs} and
$|P_{\Ga,p}|=p^{n+m}$,
\[
 k(P_{\Ga,p})=\frac{p^{2m}}{p^{n+m}}
 \operatorname{hom}(\Ga,H_p)
 =p^{m-n}\operatorname{hom}(\Ga,H_p).\qedhere
\]
\end{proof}

\subsection{Proof of the \texorpdfstring{$\SP$}{\#P} bounds}\label{ss:conjugacy-proof}

\begin{proof}
We prove the $\SP$ bounds in Theorem~\ref{t:conjugacy}, starting
with hardness.  By the Dyer--Greenhill theorem
\cite[Thm~1.1]{DG00}, counting homomorphisms to a fixed graph~$H$
is $\SP$-complete unless each component is a complete graph with
all loops present or a complete bipartite graph without loops.
Every vertex of~$H_p$ has a loop, and the zero vector is adjacent
to every vertex.  Thus~$H_p$ is connected.  It is not complete,
since $(1,0)$ and $(0,1)$ are not adjacent.  Consequently
$\operatorname{hom}(\Ga,H_p)$ is $\SP$-complete.
The input graph may be taken to be simple: repeated edges impose
no additional condition, and loops impose none since every vertex
of~$H_p$ has a loop.

Given~$\Ga$, construct the permutation generators of~$P_{\Ga,p}$
from Lemma~\ref{l:graph-group}, query its class number, and recover
\begin{equation}\label{eq:class-recovery}
 \operatorname{hom}(\Ga,H_p)
 =\frac{p^n k(P_{\Ga,p})}{p^m}.
\end{equation}
The division is exact by Lemma~\ref{l:class-identity}.
Since~$p$ is fixed, both the permutation degree and the bit lengths
in~\eqref{eq:class-recovery} are polynomially bounded; see
\eqref{eq:answer-bounds}.  The graph with no vertices has one homomorphism
and is handled directly.  This proves hardness for every fixed
odd~$p$ under the asserted group restrictions.

We next prove membership for groups of class at most two.
Let $G=\<s_1,\ldots,s_t\>\le S_d$ be such a group and, for
$g\in G$, put
\[
 H_g=\<[g,s_1],\ldots,[g,s_t]\>.
\]
Centrality of commutators makes $h\longmapsto[g,h]$ a homomorphism
from~$G$ into~$Z(G)$, with image~$H_g$.  Therefore the conjugacy
class of~$g$ is the coset
\begin{equation}\label{eq:class-coset}
 g^G=\{h^{-1}gh:h\in G\}=gH_g.
\end{equation}
By Arvind--Kurur~\cite[Thm.~10 and Cor.~12]{AK06}, its least
permutation can be computed in polynomial time.

A counting machine guesses~$g$ in its unique image-list encoding,
rejects invalid encodings, tests $g\in G$, and accepts precisely
when~$g$ is the least element of~$gH_g$.  Use fixed zero padding
to obtain witnesses of a prescribed polynomial length.  By
\eqref{eq:class-coset}, exactly one witness is accepted per class.
This proves $k(G)\in\SP$ under the class-two restriction.

Finally, that restriction is polynomial-time recognizable.
Check $[[s_i,s_j],s_k]=1$ for every triple of generators.
If these identities hold, the generator commutators generate a
central subgroup with abelian quotient, so $[G,G]\le Z(G)$.
The converse is immediate.  Rejecting inputs which fail this test
gives a total $\SP$ function agreeing with~$k$ on the restricted
class.
\end{proof}

\begin{rem}\label{r:fixed-prime}
For $p=3$, the graph~$H_3$ has nine vertices.  Its zero vertex is
adjacent to all vertices.  The remaining eight vertices form four
disjoint complete graphs on two vertices, one for each line in
$\ff_3^2$, with loops at every vertex.  If~$\Ga$ consists of one
edge, then $\operatorname{hom}(\Ga,H_3)=9+8\cdot3=33$, and
\eqref{eq:class-identity} gives $k(P_{\Ga,3})=11$.

The exponent restriction can also be checked in polynomial time
for fixed odd~$p$.  In a group of class at most two, the tests
$s_i^p=1$ imply $[s_i,s_j]^p=[s_i^p,s_j]=1$.  The class-two power
formula then gives $g^p=1$ for every~$g$, since
$p\mid\binom p2$.  Excluding the trivial group gives exponent
exactly~$p$, and Cauchy's theorem makes the finite group a
$p$-group.  Thus the fixed-prime restrictions in
Theorem~\ref{t:conjugacy} can themselves be treated as total
$\SP$-complete functions, with value zero outside the restriction.
\end{rem}

\section{Completeness for \texorpdfstring{$\#\NP$}{\#NP}}\label{s:np-completeness}

We now complete the proof of Theorem~\ref{t:conjugacy}.
Toda--Watanabe~\cite[Thm~4.1]{TW92} prove that every function
in~$\#\NP$ can be computed in polynomial time using at most one
oracle query to a function in~$\SP$.  The algorithm may perform
polynomial-time computation after receiving the answer.

\begin{proof}[Completion of the proof of Theorem~\ref{t:conjugacy}]
Membership of~$k$ in~$\#\NP$ for permutation groups given by
generators is proved by Pak--Zhang~\cite{PZ26}.
Let $f\in\#\NP$.  By the Toda--Watanabe theorem, choose a
function $F\in\SP$ and a polynomial-time algorithm computing~$f$
with at most one query to~$F$.
The $\SP$-hardness proved in~$\S$\ref{ss:conjugacy-proof} gives a
polynomial-time algorithm computing~$F$ with oracle~$k$.
Replace the query to~$F$ by this algorithm.
The query has polynomial length in the original input, so the
resulting computation still takes polynomial time.
Thus every $f\in\#\NP$ has a polynomial-time Turing reduction
to~$k$, proving completeness.

For every fixed odd prime~$p$, the hardness proof
in~$\S$\ref{ss:conjugacy-proof} uses only $p$-groups of nilpotency
class at most two and exponent~$p$.  The same substitution therefore
proves $\#\NP$-hardness under these restrictions.
\end{proof}

\begin{rem}
Under polynomial-time Turing reductions, every $\SP$-complete
function is also $\#\NP$-complete, by the same argument.
Thus the $\#\NP$-completeness assertion does not exclude
$k\in\SP$ for arbitrary permutation groups.
The composed reduction may use more than one query to~$k$.
\end{rem}

\section{Related graph polynomials}\label{s:polynomials}

We now give two further connections for the graphical groups and an
independent construction using the Tutte polynomial.  The first
gives another proof for abelian subgroups, and the second records
the consequence for Rossmann's class-counting polynomial.
Until~$\S$\ref{ss:tutte}, let~$\Ga=(V,E)$ be a simple graph with
$n\ge1$ vertices and $m$ edges.

\subsection{Abelian subgroups and isotropic subspaces}\label{ss:qiao}
For a prime power~$q$, let $\ff_q$ be the field with $q$ elements,
and define
\[
 \be_q:\ff_q^V\times\ff_q^V\longrightarrow\ff_q^E,
 \qquad
 \be_q(v,v')_{\{i,j\}}=v_i v'_j-v_j v'_i\quad(i<j).
\]
A subspace $U\le\ff_q^V$ is \emph{totally isotropic} if
$\be_q(u,u')=0$ for all $u,u'\in U$.
Write $i_r(\Ga)$ for the number of independent sets of size~$r$.
Let $\alpha$ be the largest size of an independent set.
Qiao's theorem~\cite[Thm~1.2]{Qia26} gives polynomials
$c_r(X)\in\zz[X]$, for $1\le r\le\alpha$, such that $c_r(q)$
counts the $r$-dimensional totally isotropic subspaces over~$\ff_q$,
and
\begin{equation}\label{eq:qiao-specialization}
 c_r(1)=i_r(\Ga).
\end{equation}
This polynomiality theorem appeared already as Theorem~1.3 in the
2024 preprint.  Set $c_0(X)=1$, and set $c_r(X)=0$ for
$\alpha<r\le n$.  These choices have the same counting interpretation.
Indeed, write a basis of an isotropic subspace as the columns of an
$n\times r$ matrix and choose $r$ linearly independent rows.
Their indices form an independent set: rows corresponding to adjacent
vertices must be linearly dependent, by isotropy.  Hence $r\le\alpha$.
Thus the interpretation and~\eqref{eq:qiao-specialization} hold
for every $0\le r\le n$.

For integers $0\le j\le M$, the \emph{Gaussian binomial coefficient}
\[
 \genfrac{[}{]}{0pt}{}{M}{j}_q
 =\prod_{h=0}^{j-1}\frac{q^{M-h}-1}{q^{j-h}-1}
\]
counts the $j$-dimensional subspaces of~$\ff_q^M$.
The empty product is~$1$.  Its recurrence
\[
 \genfrac{[}{]}{0pt}{}{M}{j}_q
 =\genfrac{[}{]}{0pt}{}{M-1}{j}_q
 +q^{M-j}\genfrac{[}{]}{0pt}{}{M-1}{j-1}_q
 \qquad(1\le j<M),
\]
with boundary values~$1$ at $j=0,M$, shows that it is an integer
polynomial of degree $j(M-j)$, with value $\binom Mj$ at~$q=1$.
Define
\begin{equation}\label{eq:abelian-polynomial}
 A_\Ga(X)=\sum_{r=0}^n c_r(X)
   \sum_{j=0}^m\genfrac{[}{]}{0pt}{}{m}{j}_X X^{r(m-j)}.
\end{equation}

\begin{lemma}\label{l:abelian-polynomial}
The polynomial $A_\Ga(X)\in\zz[X]$ has degree at most
$\lfloor(n+m)^2/4\rfloor$.  For every odd prime~$p$,
\[
 A_\Ga(p)=a(P_{\Ga,p}),\qquad
 A_\Ga(1)=2^m\iota(\Ga).
\]
\end{lemma}

\begin{proof}
Put $Y=\ff_p^E$ and identify it with the central subgroup
$\{0\}\oplus\ff_p^E$.  Let $\pi:P_{\Ga,p}\longrightarrow\ff_p^V$
be projection onto the vertex coordinates.  By~\eqref{eq:derived}, the subgroup~$Y$ is
the commutator subgroup.  Let~$H$ be an abelian subgroup and put
\[
 U=\pi(H),\qquad K=H\cap Y,\qquad
 \dim U=r,\qquad\dim K=j.
\]
Lemma~\ref{l:linear-subgroups} makes~$H$ a linear subspace, and
the commutator formula makes~$U$ totally isotropic.

For fixed~$U$ and~$K$, the possible~$H$ correspond bijectively to
linear maps $f:U\longrightarrow Y/K$, by
\[
 H=\{(u,w):u\in U,\ w+K=f(u)\}.
\]
Indeed, each~$H$ specifies a unique coset~$w+K$ over~$u$, and
this dependence is linear.  Conversely, this formula defines an
abelian subgroup with projection~$U$ and intersection~$K$.
There are $p^{r(m-j)}$ maps~$f$, and
$\genfrac{[}{]}{0pt}{}{m}{j}_p$ choices for~$K$.
Summing over~$U$ and~$K$ proves $A_\Ga(p)=a(P_{\Ga,p})$.
The choice $K=Y$ counts the abelian subgroups containing the
commutator subgroup; the other choices count all the remaining ones.

At~$X=1$, equation~\eqref{eq:qiao-specialization} gives
\[
 A_\Ga(1)=\sum_{r=0}^n i_r(\Ga)
                \sum_{j=0}^m\binom mj
 =2^m\iota(\Ga).
\]
For the degree bound, put $N=n+m$ and $D=\lfloor N^2/4\rfloor$.
Every abelian subgroup is a subspace of an $N$-dimensional space,
so for every odd prime~$p$,
\[
 0<A_\Ga(p)\le\sum_{j=0}^{N}\genfrac{[}{]}{0pt}{}{N}{j}_p.
\]
The polynomial on the right has degree~$D$.
Since the inequality holds for arbitrarily large primes,
$\deg A_\Ga\le D$.
\end{proof}

This gives another proof of the abelian-subgroup part of
Theorem~\ref{t:subgroups}.  Put $D=\lfloor(n+m)^2/4\rfloor$
and take the first $D+1$ odd primes~$p$,
which are polynomially bounded in $D+1$ by~\cite{RS62}.
Construct~$P_{\Ga,p}$ and query~$a(P_{\Ga,p})$ at these primes.
Polynomial interpolation recovers~$A_\Ga$, and evaluation at~$1$,
followed by division by~$2^m$, recovers~$\iota(\Ga)$.
The degree bound and~\eqref{eq:answer-bounds} give polynomial bit
complexity for the interpolation.  Thus the reduction is
deterministic and polynomial-time, with~$p$ allowed to vary.

\begin{rem}
The specialization $A_\Ga(1)$ is the same coordinate-subgroup
count obtained from the diagonal action in
Lemma~\ref{l:congruences}.  In fact, when $p\equiv1\pmod\ell$,
the integer polynomial~$A_\Ga$ gives
\[
 a(P_{\Ga,p})=A_\Ga(p)\equiv A_\Ga(1)
 =2^m\iota(\Ga)\pmod\ell.
\]
Here the group counts are evaluated only at prime fields.
If~$p$ is replaced by a proper odd prime power~$q$ in the group
law~\eqref{eq:group-law}, a subgroup need not be $\ff_q$-linear,
so the same formula does not in general count all abelian subgroups.
\end{rem}

\subsection{The class-counting polynomial}\label{ss:rossmann}
For $U\subseteq V$, let $\Ga[U]$ be the graph induced by~$U$,
let $c_\Ga(U)$ be its number of connected components, and put
$c_\Ga(\varnothing)=0$.  The \emph{closed neighborhood}
$N_\Ga[U]$ consists of~$U$ and all vertices adjacent to a vertex
of~$U$.  Rossmann's class-counting polynomial is
\begin{equation}\label{eq:rossmann-polynomial}
 f_\Ga(X)=\sum_{U\subseteq V}(X-1)^{|U|}
 X^{m+c_\Ga(U)-|N_\Ga[U]|}.
\end{equation}
It satisfies $f_\Ga(p)=k(P_{\Ga,p})$ for every odd prime~$p$;
see~\cite[Thm~1.2 and Cor.~B]{Ros22}.

\begin{cor}\label{c:rossmann}
For every fixed odd prime~$p$, computing $f_\Ga(p)$ from~$\Ga$
is $\SP$-complete.  Computing the coefficient list of~$f_\Ga(X)$
is $\SP$-hard.
\end{cor}

\begin{proof}
The fixed-prime reduction in~$\S$\ref{ss:conjugacy-proof} proves
hardness of~$f_\Ga(p)$.  Its membership in~$\SP$ follows from
Theorem~\ref{t:conjugacy} and the explicit permutation construction.

To compute~$f_\Ga(p)$ from its coefficients, evaluate at~$p$.
We check that the coefficient list has polynomial length.
A spanning forest in~$\Ga[U]$, together with one edge from every
vertex of $N_\Ga[U]\setminus U$ to~$U$, uses
$|N_\Ga[U]|-c_\Ga(U)$ edges.  Hence the exponents in
\eqref{eq:rossmann-polynomial} are nonnegative.
The degree is at most~$m+n$, and the sum of the absolute values
of the coefficients is at most
\[
 \sum_{U\subseteq V}2^{|U|}=3^n.
\]
Thus the coefficient list and its evaluation have polynomial
bit complexity.  This proves the second assertion.
\end{proof}

We discuss the relation of Corollary~\ref{c:rossmann} to
Rossmann's question and to the subsequent work
in~$\S$\ref{ss:final-conjugacy}.

\subsection{Conjugacy classes and the Tutte polynomial}\label{ss:tutte}
In this subsection, the graph~$\Ga=(V,E)$ may have parallel edges
and loops.  Put $n=|V|$, $m=|E|$, and let~$c$ be the number of
connected components of~$\Ga$.
For $F\subseteq E$, let $c(F)$ be the number of components of the
spanning graph $(V,F)$.  The \emph{Tutte polynomial} is
\[
 T_\Ga(x,y)=\sum_{F\subseteq E}
 (x-1)^{c(F)-c}(y-1)^{|F|-n+c(F)}.
\]
A group is \emph{metabelian} if its commutator subgroup is abelian.

\begin{lemma}\label{l:tutte}
From~$\Ga$, one can construct in polynomial time a permutation
group $G_\Ga\le S_{\max\{1,3m\}}$ such that
\[
 k(G_\Ga)=T_\Ga(3,3).
\]
The group is metabelian and has exponent dividing six.
\end{lemma}

\begin{proof}
Let $C\le\ff_2^E$ be the \emph{binary cut space}, defined as the
image of
\[
 \delta:\ff_2^V\longrightarrow\ff_2^E,\qquad
 (\delta a)_{uv}=a_u+a_v.
\]
A loop has zero cut coordinate.  The kernel consists of labelings
constant on each connected component, so $|C|=2^{n-c}$.
On the set $\ff_3^E\times C$, define
\[
 (x,a)(y,b)=(x+(-1)^a y,a+b),
\]
where multiplication by $(-1)^a$ is coordinatewise.
This is the semidirect product $G_\Ga=\ff_3^E\rtimes C$ for the
action which negates coordinate~$e$ when $a_e=1$.
In particular, $|G_\Ga|=3^m2^{n-c}$.

Use a three-point block $\{(e,0),(e,1),(e,2)\}$ for every edge.
Include a $3$-cycle on each block, and for each vertex~$v$ include
the product of the transpositions $(e,1)\leftrightarrow(e,2)$ over
its incident nonloop edges.  The cycles generate~$\ff_3^E$, and
the vertex permutations generate the action of~$C$.
These permutations therefore give a faithful action of~$G_\Ga$
on $3m$ points.  For $m=0$, use one identity generator on one point.
The group is metabelian because its normal subgroup and quotient
are abelian.  Its exponent divides six, since it is a subgroup
of the direct product~$S_3^m$.

For fixed $a,b\in C$, the elements $(x,a)$ and $(y,b)$ commute
if and only if
\[
 \bigl(1-(-1)^{b_e}\bigr)x_e
 =\bigl(1-(-1)^{a_e}\bigr)y_e\qquad(e\in E).
\]
There are nine choices for $(x_e,y_e)$ when $a_e=b_e=0$,
and three otherwise.  Put $z(a,b)=|\{e:a_e=b_e=0\}|$.
Counting commuting pairs and applying~\eqref{eq:commuting-pairs}
gives
\[
 k(G_\Ga)=2^{-(n-c)}\sum_{a,b\in C}3^{z(a,b)}.
\]

A labeling $\si:V\longrightarrow\ff_2^2$ is a pair of binary
vertex labelings.  Its two cut vectors specify a pair $(a,b)\in C^2$,
and every such pair has $4^c$ preimages.
The condition $a_e=b_e=0$ says that the endpoints of~$e$ have
the same label.  Consequently,
\[
 k(G_\Ga)=2^{-(n+c)}
 \sum_{\si:V\to\ff_2^2}
 3^{|\{uv\in E:\si(u)=\si(v)\}|}.
\]
For each edge, expand its factor as
$1+2\mathbf1_{\{\si(u)=\si(v)\}}$, where $\mathbf1$ is~$1$
when the indicated equality holds and~$0$ otherwise.
For a chosen set $F\subseteq E$, the permitted labelings are
constant on the components of $(V,F)$, giving $4^{c(F)}$ choices.
Thus
\[
 k(G_\Ga)=2^{-(n+c)}\sum_{F\subseteq E}2^{|F|}4^{c(F)}
 =T_\Ga(3,3).\qedhere
\]
\end{proof}

Jaeger--Vertigan--Welsh~\cite[Prop.~1]{JVW90} prove that evaluating
$T_\Ga(3,3)$ is $\SP$-hard.  Lemma~\ref{l:tutte} therefore gives
another proof of hardness of~$k(G)$.  As in
Lemma~\ref{l:class-identity}, the group construction turns a count
of commuting pairs into a sum over vertex labelings.  Here the
labelings give the Tutte evaluation directly.

\section{Final remarks}\label{s:final}

\subsection{Counting subgroups}\label{ss:final-subgroups}
The membership proof illustrates the distinction between counting
objects and counting their descriptions; see~\cite{Pak24} for the
general viewpoint.  A subgroup can have many generating lists.
The canonical sequence of Hulpke--Linton~\cite[Alg.~10]{HL03}
selects one of them in polynomial time, giving one witness per
subgroup.  The same choice works when the subgroup is required to
be abelian, nilpotent or solvable, since these properties can be
tested in polynomial time.

For hardness, the diagonal automorphisms in~$\S$\ref{s:subgroups}
reduce both subgroup counts modulo an auxiliary prime to counts of
coordinate subgroups.  The fixed subgroups give~$F(\Ga)$ in the
first case and $2^m\iota(\Ga)$ in the abelian case;
see Lemma~\ref{l:congruences}.  Related diagonal automorphisms
occur in Evseev's work on reduced zeta functions
\cite[Thm~3.2 and Example~4.1]{Evs09}.  There the argument uses
Euler characteristics, while here fixed subgroups give congruences
for finite counts.

The abelian-subgroup result has another connection with graph
independence.  Bei, Chen, Guan, Qiao and Sun proved $\NP$-hardness
of deciding whether a matrix group over an odd prime field contains
an abelian subgroup of at least a specified order
\cite[Thm~14 of the extended abstract]{BCGQS21}.
Qiao's polynomiality theorem~\cite[Thm~1.2]{Qia26}, first proved
in the 2024 preprint, yields the abelian-subgroup part of
Theorem~\ref{t:subgroups} by interpolation.  We make this deduction
explicit in~$\S$\ref{ss:qiao}, including the passage from abelian
subgroups containing the commutator subgroup to all abelian
subgroups.  The specialization $A_\Ga(1)=2^m\iota(\Ga)$ gives
the same coordinate-subgroup count as the diagonal action.
Both reductions allow the prime to vary.

\subsection{Counting conjugacy classes}\label{ss:final-conjugacy}
The complexity question in~\cite[$\S$13.5(5)]{Pak24} concerns
precisely permutation groups given by generators.
The $\SP$-hardness proof of Theorem~\ref{t:conjugacy} combines
the graphical-group identity~\eqref{eq:class-identity} with the
Dyer--Greenhill theorem~\cite{DG00}.  The $\SP$-membership proof uses
the same least-element search as the subgroup proof: central
commutators make a conjugacy class a coset, as
in~\eqref{eq:class-coset}.  This argument applies to groups of class
at most two.

There is also a direct connection with counting group homomorphisms.
For a finite simple graph~$\Ga=(V,E)$ with $n=|V|\ge1$ and $m=|E|$, let
\[
 \Lambda_\Ga=\<x_v\ (v\in V)\mid
 [x_u,x_v]=1\ \text{for }\{u,v\}\in E\>
\]
be its \emph{right-angled Artin group}.  Write
$\operatorname{Hom}(K,H)$ for the set of group homomorphisms from~$K$
to~$H$.  A homomorphism from~$\Lambda_\Ga$ to~$H$ is exactly an
assignment of an element of~$H$ to each vertex, with adjacent
vertices assigned commuting elements.  For every fixed finite
nonabelian~$H$, counting these assignments is $\SP$-hard by the
proof of Nordh--Jonsson~\cite[Thm~8]{NJ04}; the homomorphism
formulation is stated explicitly by Samperton--Wei\ss~\cite[Cor.~1.1.1]{SW26}.

To see the connection, fix an odd prime~$p$, and let~$U_p$ be the
group of upper triangular $3\times3$ matrices over~$\ff_p$ with
all diagonal entries equal to~$1$.  Write its remaining entries
as $(a,b,c)$ in positions $(1,2),(2,3),(1,3)$, respectively.
Two such matrices commute exactly when $ab'-a'b=0$, with the
central entries~$c,c'$ unrestricted.  Thus each graph homomorphism
from~$\Ga$ to~$H_p$, defined in~$\S$\ref{ss:commuting},
has $p^n$ lifts to a group homomorphism $\Lambda_\Ga\to U_p$,
so equation~\eqref{eq:class-identity} gives
\begin{equation}\label{eq:hom-class}
 p^m\,\#\operatorname{Hom}(\Lambda_\Ga,U_p)
 =p^{2n}\,k(P_{\Ga,p}).
\end{equation}
Together with the polynomial-degree permutation representation in
Lemma~\ref{l:graph-group}, this gives another deduction of the
$\SP$-hardness assertion in Theorem~\ref{t:conjugacy} from the earlier
commutation-counting results.

Rossmann~\cite[Question~1.9]{Ros22} asks whether computing the
class-counting polynomial~$f_\Ga(X)$ is $\NP$-hard.
In a poster abstract, Prosperi~\cite{Pro26} has announced
$\NP$-hardness of the graph invariant determining its degree.
By~\cite[eq.~(7.2)]{Ros22},
this already implies $\NP$-hardness of computing the coefficient
list of~$f_\Ga$.  Corollary~\ref{c:rossmann} gives the stronger conclusion
of $\SP$-hardness at every fixed odd prime, including~$3$.
In comparison, the proof using~$A_\Ga$ interpolates at varying primes.

The construction in~$\S$\ref{ss:tutte} gives a further connection:
$k(G_\Ga)=T_\Ga(3,3)$ for metabelian permutation groups of exponent
dividing six.  Here counting commuting pairs again becomes a sum
over vertex labelings, and the hardness follows from
Jaeger--Vertigan--Welsh~\cite{JVW90}.

\end{document}